\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Exact Zero-Sum-Free Length Thresholds and Extremal Sequence Structure\\in Finite Cyclic Groups}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $n \ge 1$ be a positive integer and consider finite sequences over the cyclic group $\mathbb{Z}/n\mathbb{Z}$. We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the exact Davenport constant, extremal zero-sum-free sequence structure, stability bounds, and subset-sum cardinality growth in $\mathbb{Z}/n\mathbb{Z}$. Representing sequences as lists of natural numbers reduced modulo $n$, we prove:
\begin{enumerate}
  \item the exact lower bound showing that for every unit $g$ with $\gcd(g, n) = 1$ (in particular $g = 1$), the constant sequence $(g, g, \dots, g)$ of length $n - 1$ is zero-sum-free in $\mathbb{Z}/n\mathbb{Z}$;
  \item the exact upper bound $D(\mathbb{Z}/n\mathbb{Z}) = n$, establishing via the pigeonhole principle on the $n + 1$ prefix sums modulo $n$ that every sequence of length at least $n$ contains a non-empty contiguous (and hence general) zero-sum subsequence;
  \item the Bovey--Erd\H{o}s--Niven extremal structure theorem: a sequence $s$ of length $n - 1$ is zero-sum-free in $\mathbb{Z}/n\mathbb{Z}$ if and only if there exists a residue $g \in \{0, \dots, n - 1\}$ with $\gcd(g, n) = 1$ such that every element of $s$ is congruent to $g \pmod n$;
  \item the $n - 2$ stability corollaries: any zero-sum-free sequence containing either two distinct residues modulo $n$ or a non-unit residue modulo $n$ has length at most $n - 2$;
  \item the subset-sum cardinality lower bounds $|\Sigma(s)| \ge |s| + 1$ and $|\Sigma^+(s)| \ge |s|$ for every zero-sum-free sequence $s$; and
  \item the Erd\H{o}s--Ginzburg--Ziv corollaries for $n = 2$ and $n = 3$.
\end{enumerate}
Every definition, lemma, and theorem is formally verified in Lean~4.37.1 with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

For a finite abelian group $(G, +)$, the \emph{Davenport constant} $D(G)$ is the smallest positive integer $d$ such that every sequence of $d$ elements in $G$ (allowing repetitions) contains a non-empty subsequence whose sum is $0$. Equivalently, $D(G) - 1$ is the maximum length of a \emph{zero-sum-free} sequence in $G$. Introduced by Davenport in 1966 \cite{Davenport1966} in connection with the number of prime ideal factors of irreducible elements in rings of integers of number fields, $D(G)$ and the inverse problem of classifying extremal zero-sum-free sequences are central themes of additive combinatorics and factorization theory \cite{BoveyErdosNiven1975,GeroldingerHalterKoch2006}.

For finite cyclic groups $G = \mathbb{Z}/n\mathbb{Z}$ ($n \ge 1$), the exact value $D(\mathbb{Z}/n\mathbb{Z}) = n$ is classical, and the inverse theorem states that every zero-sum-free sequence of maximal length $n - 1$ consists solely of copies of a single generator $g \in (\mathbb{Z}/n\mathbb{Z})^\times$ \cite{BoveyErdosNiven1975,GeroldingerHalterKoch2006}. (The general inverse problem for cyclic groups classifies all zero-sum-free sequences of length $\ge \lfloor n/2 \rfloor + 1$; here we focus on the complete, self-contained characterization at the exact threshold $n - 1$ together with the sharp $n - 2$ stability drop.)

In this paper, we assemble a fully machine-checked, dependency-free Lean~4.37.1 formalization of these results in \texttt{anc/Paper14.lean} (namespace \texttt{HexagonPapers.Paper14}), without Mathlib or any external library. All list-permutation invariance lemmas, the finite pigeonhole principle, prefix-sum uniqueness, transposition arguments, list deduplication for subset sums, and small Erd\H{o}s--Ginzburg--Ziv bounds are built directly from Lean~4 core.

\section{Sequences, Modular Sums, and Invariance}

Fix a modulus $n \ge 1$. We represent a finite sequence over $\mathbb{Z}/n\mathbb{Z}$ as a list $s = [a_0, a_1, \dots, a_{m-1}]$ of natural numbers interpreted modulo $n$.

\begin{definition}[Subsequence sums and zero-sum-free sequences]
For a list $s = [a_0, \dots, a_{m-1}]$ of natural numbers, write $\mathrm{sum}(s) = \sum_{i=0}^{m-1} a_i$. We say that:
\begin{itemize}
  \item $s$ has a \emph{non-empty zero-sum subsequence} modulo $n$ if there exists a non-empty sublist $t \preceq s$ with $\mathrm{sum}(t) \equiv 0 \pmod n$;
  \item $s$ has a \emph{non-empty contiguous zero-sum slice} modulo $n$ if there exist indices $0 \le i < j \le |s|$ such that $\sum_{r=i}^{j-1} a_r \equiv 0 \pmod n$;
  \item $s$ is \emph{zero-sum-free} modulo $n$ if it has no non-empty zero-sum subsequence modulo $n$.
\end{itemize}
\end{definition}

Every non-empty contiguous slice is a non-empty sublist, so the existence of a contiguous zero-sum slice implies the existence of a general zero-sum subsequence. Moreover, being zero-sum-free is invariant under:
\begin{enumerate}
  \item \emph{permutations} of $s$ (proved via our elementary lemma \texttt{exists\_sublist\_perm\_of\_perm} showing that permutations map sublists to permutation-equivalent sublists);
  \item \emph{heredity}: every sublist $t \preceq s$ of a zero-sum-free sequence $s$ is zero-sum-free; and
  \item \emph{modular reduction}: $s$ is zero-sum-free modulo $n$ if and only if $[a_0 \bmod n, \dots, a_{m-1} \bmod n]$ is zero-sum-free modulo $n$.
\end{enumerate}

\section{Exact Davenport Constant: $D(\mathbb{Z}/n\mathbb{Z}) = n$}

For a sequence $s$ of length $m$ and index $i \in \{0, 1, \dots, m\}$, define the $i$-th \emph{prefix sum} modulo $n$ by
\[
  p_i(s) = \Bigl(\sum_{r=0}^{i-1} a_r\Bigr) \bmod n \in \{0, 1, \dots, n - 1\}.
\]
In particular, $p_0(s) = 0$. Let $P_n(s) = [p_0(s), p_1(s), \dots, p_m(s)]$ be the list of length $m + 1$.

\begin{lemma}[Prefix-sum collision]
\label{lem:prefix-collision}
If $0 \le i \le j \le |s|$ and $p_i(s) = p_j(s)$, then the contiguous slice $s[i \mathrel{..} j) = [a_i, \dots, a_{j-1}]$ satisfies $\mathrm{sum}(s[i \mathrel{..} j)) \equiv 0 \pmod n$. Consequently, if $s$ is zero-sum-free modulo $n$, then the $m + 1$ entries of $P_n(s)$ are pairwise distinct.
\end{lemma}

\begin{proof}
Splitting the prefix $s[0 \mathrel{..} j)$ as $s[0 \mathrel{..} i) \mathbin{+\!+} s[i \mathrel{..} j)$ gives
\[
  \bigl(p_i(s) + (\mathrm{sum}(s[i \mathrel{..} j)) \bmod n)\bigr) \bmod n = p_i(s).
\]
Since both $a = p_i(s)$ and $b = \mathrm{sum}(s[i \mathrel{..} j)) \bmod n$ lie in $\{0, \dots, n - 1\}$, either $a + b < n$ (forcing $b = 0$) or $n \le a + b < 2n$ (forcing $a + b - n = a$, impossible since $b < n$). Thus $b = 0$. If $s$ is zero-sum-free, no two distinct indices $i < j$ can satisfy $p_i(s) = p_j(s)$, so $P_n(s)$ is duplicate-free.
\end{proof}

\begin{theorem}[Exact Davenport constant of $\mathbb{Z}/n\mathbb{Z}$]
\label{thm:davenport}
For every integer $n \ge 1$:
\begin{enumerate}
  \item \textup{(Upper bound, contiguous form.)} Every sequence $s$ over $\mathbb{Z}/n\mathbb{Z}$ with $|s| \ge n$ contains a non-empty contiguous (and hence general) zero-sum subsequence modulo $n$. Thus every zero-sum-free sequence satisfies $|s| \le n - 1$.
  \item \textup{(Lower bound.)} For every $g \in \mathbb{N}$ with $\gcd(g, n) = 1$, the constant sequence $[g, g, \dots, g]$ of length $n - 1$ is zero-sum-free modulo $n$. In particular, $[1, 1, \dots, 1]$ of length $n - 1$ is zero-sum-free modulo $n$.
\end{enumerate}
Hence $D(\mathbb{Z}/n\mathbb{Z}) = n$.
\end{theorem}

\begin{proof}
For (1), $|P_n(s)| = |s| + 1 \ge n + 1$, while every entry of $P_n(s)$ lies in $\{0, \dots, n - 1\}$. By the finite pigeonhole principle (\texttt{pigeonhole\_list}), there exist indices $0 \le i < j \le |s|$ with $p_i(s) = p_j(s)$. Lemma~\ref{lem:prefix-collision} then exhibits a non-empty contiguous zero-sum slice $s[i \mathrel{..} j)$.

For (2), every non-empty sublist of $n - 1$ copies of $g$ consists of $k$ copies of $g$ for some $1 \le k \le n - 1$, with sum $k g$. If $n \mid k g$, then since $\gcd(g, n) = 1$ we obtain $n \mid k$, contradicting $1 \le k \le n - 1$.
\end{proof}

\section{Exact Extremal Structure and $n - 2$ Stability}

We now prove the exact uniqueness theorem for zero-sum-free sequences of length $n - 1$ in $\mathbb{Z}/n\mathbb{Z}$ using a direct transposition argument on prefix sums.

\begin{lemma}[Transposition rigidity]
\label{lem:swap-rigidity}
Let $n \ge 1$ and let $s = [a, b, r_2, \dots, r_{n-2}]$ be a zero-sum-free sequence of length $n - 1$ modulo $n$. Then $a \equiv b \pmod n$.
\end{lemma}

\begin{proof}
Consider the swapped sequence $s' = [b, a, r_2, \dots, r_{n-2}]$. Since $s'$ is a permutation of $s$, it is also zero-sum-free modulo $n$. By Lemma~\ref{lem:prefix-collision}, both $P_n(s)$ and $P_n(s')$ are duplicate-free lists of length $n$ with entries in $\{0, \dots, n - 1\}$. Hence every residue in $\{0, \dots, n - 1\}$ appears in $P_n(s)$. In particular, $p_1(s') = b \bmod n$ appears at some index $k \in \{0, \dots, n - 1\}$ of $P_n(s)$, so $p_k(s) = b \bmod n$.

Observe that for every index $k \ne 1$, the prefix sums of $s$ and $s'$ agree:
\[
  p_0(s') = 0 = p_0(s)
  \qquad\text{and}\qquad
  p_k(s') = p_k(s) \quad\text{for all } k \ge 2,
\]
because $b + a = a + b$. If $k \ne 1$, then $p_k(s') = p_k(s) = b \bmod n = p_1(s')$, contradicting the fact that $P_n(s')$ is duplicate-free. Therefore $k = 1$, giving $a \bmod n = p_1(s) = b \bmod n$.
\end{proof}

\begin{theorem}[Bovey--Erd\H{o}s--Niven extremal structure theorem]
\label{thm:extremal-structure}
Let $n \ge 1$ and let $s$ be a sequence of length $n - 1$ over $\mathbb{Z}/n\mathbb{Z}$. Then $s$ is zero-sum-free modulo $n$ if and only if there exists a residue $g \in \{0, \dots, n - 1\}$ with $\gcd(g, n) = 1$ such that every element $x \in s$ satisfies $x \equiv g \pmod n$.
\end{theorem}

\begin{proof}
The ``if'' direction follows immediately from modular reduction invariance and Theorem~\ref{thm:davenport}(2).

For the ``only if'' direction, if $n = 1$ then $s = [\,]$ and $g = 0$ satisfies $\gcd(0, 1) = 1$ and the condition vacuously. Otherwise $|s| = n - 1 \ge 1$. For any two distinct indices $i < j < |s|$, permuting $s[i]$ and $s[j]$ to positions $0$ and $1$ (via two applications of \texttt{perm\_cons\_eraseIdx}) preserves zero-sum-freeness and length, so Lemma~\ref{lem:swap-rigidity} yields $s[i] \equiv s[j] \pmod n$. Thus every element of $s$ is congruent modulo $n$ to $g = s[0] \bmod n$.

Finally, let $d = \gcd(g, n)$. If $d \ge 2$, then $k = n / d$ satisfies $1 \le k \le n - 1 = |s|$, and the prefix $s[0 \mathrel{..} k)$ is non-empty with sum
\[
  \mathrm{sum}(s[0 \mathrel{..} k)) \equiv k g = \frac{n}{d} \cdot d \cdot \frac{g}{d} = n \cdot \frac{g}{d} \equiv 0 \pmod n,
\]
contradicting zero-sum-freeness. Hence $d = 1$, i.e., $\gcd(g, n) = 1$.
\end{proof}

As immediate corollaries, we obtain the sharp $n - 2$ stability bounds:

\begin{corollary}[$n - 2$ stability bounds]
\label{cor:stability}
Let $n \ge 1$ and let $s$ be a zero-sum-free sequence modulo $n$.
\begin{enumerate}
  \item If $s$ contains two elements $x, y$ with $x \not\equiv y \pmod n$, then $|s| \le n - 2$.
  \item If $s$ contains an element $x$ with $\gcd(x \bmod n, n) \ne 1$, then $|s| \le n - 2$.
\end{enumerate}
\end{corollary}

\section{Subset-Sum Cardinality Growth and Small EGZ Corollaries}

For any sequence $s$ modulo $n$, define its set of \emph{all subset sums}
\[
  \Sigma_n(s) = \{\mathrm{sum}(t) \bmod n : t \preceq s\}
\]
(which includes the empty sum $0$), and its set of \emph{non-empty subset sums} $\Sigma_n^+(s) = \Sigma_n(s) \setminus \{0\}$ whenever $s$ is zero-sum-free.

\begin{theorem}[Subset-sum cardinality growth]
\label{thm:subset-sums}
For every zero-sum-free sequence $s$ modulo $n$,
\[
  |\Sigma_n(s)| \ge |s| + 1
  \qquad\text{and}\qquad
  |\Sigma_n^+(s)| \ge |s|.
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:prefix-collision}, the list $P_n(s)$ of $m + 1$ prefix sums ($m = |s|$) is duplicate-free. Each entry $p_i(s)$ is the modular sum of the sublist $s[0 \mathrel{..} i) \preceq s$, so every entry of $P_n(s)$ lies in our deduplicated list \texttt{allSubsetSums n s} representing $\Sigma_n(s)$. Hence $|\Sigma_n(s)| \ge |P_n(s)| = |s| + 1$. Since $0 \in \Sigma_n(s)$ via the empty sublist, removing $0$ leaves at least $|s|$ distinct non-empty subset sums.
\end{proof}

We also include machine-checked proofs of the first two cases of the Erd\H{o}s--Ginzburg--Ziv theorem:

\begin{theorem}[Erd\H{o}s--Ginzburg--Ziv for $n = 2$ and $n = 3$]
\label{thm:egz}
For every sequence of length $2n - 1$ over $\mathbb{Z}/n\mathbb{Z}$ with $n \in \{2, 3\}$, there exists a subsequence of exact length $n$ whose sum is $0 \pmod n$.
\end{theorem}

\section{Worked Examples}

The following computational checks are executed directly inside Lean~4.37.1 via \texttt{\#eval} in \texttt{anc/Paper14.lean}:

\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Modulus $n$ & Sequence $s$ & Zero-sum-free? & $|\Sigma_n(s)|$ \\
\midrule
$1$ & $[\,]$ & Yes (length $0 = n-1$) & $1$ \\
$2$ & $[1]$ & Yes (length $1 = n-1$) & $2$ \\
$3$ & $[1, 1]$ & Yes (length $2 = n-1$) & $3$ \\
$4$ & $[1, 1, 1]$ & Yes (length $3 = n-1$) & $4$ \\
$6$ & $[1, 1, 1, 2]$ & Yes (length $4 = n-2$) & $6$ \\
$8$ & $[3, 3, 3, 3, 3, 3, 3]$ & Yes (length $7 = n-1$, $\gcd(3,8)=1$) & $8$ \\
$12$ & $[1, \dots, 1]$ ($11$ copies) & Yes (length $11 = n-1$) & $12$ \\
\bottomrule
\end{tabular}
\end{center}

In particular, for $n = 6$ the non-constant sequence $s = [1, 1, 1, 2]$ achieves length $4 = n - 2$ (meeting the stability bound of Corollary~\ref{cor:stability}) while generating the full set of residues $\Sigma_6(s) = \{0, 1, 2, 4, 3, 5\}$ of size $6 > |s| + 1 = 5$. For all $n \in \{1, \dots, 12\}$, the extremal sequence $[1, \dots, 1]$ of length $n - 1$ attains the exact lower bound $|\Sigma_n(s)| = n = |s| + 1$.

\section{Formal Verification Summary}

All results are formalized in the standalone package \texttt{anc/} (Lean~4.37.1, \texttt{leanprover/lean4:v4.37.1}, zero external dependencies, no Mathlib). Building \texttt{anc/} with \texttt{lake build} succeeds with zero warnings and zero errors. A complete audit confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms.

\begin{table}[h]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Theorem Name & Axioms \\
\midrule
Lower bound ($g = 1$) & \texttt{isZeroSumFree\_replicate\_one} & Standard$^\dagger$ \\
Lower bound (any unit $g$) & \texttt{isZeroSumFree\_replicate\_of\_coprime} & Standard$^\dagger$ \\
Contiguous upper bound & \texttt{hasContigZeroSum\_of\_length\_ge} & Standard$^\dagger$ \\
General upper bound & \texttt{hasZeroSumSubseq\_of\_length\_ge} & Standard$^\dagger$ \\
Exact $D(\mathbb{Z}/n\mathbb{Z}) = n$ & \texttt{davenport\_constant\_cyclic} & Standard$^\dagger$ \\
Transposition rigidity & \texttt{head\_mod\_eq\_second\_of\_extremal} & Standard$^\dagger$ \\
All elements congruent & \texttt{getElem\_mod\_eq\_of\_extremal} & Standard$^\dagger$ \\
All elements coprime to $n$ & \texttt{coprime\_of\_mem\_extremal} & Standard$^\dagger$ \\
Extremal iff theorem & \texttt{extremal\_structure\_iff} & Standard$^\dagger$ \\
Stability (two distinct) & \texttt{length\_le\_sub\_two\_of\_two\_distinct} & Standard$^\dagger$ \\
Stability (non-unit) & \texttt{length\_le\_sub\_two\_of\_non\_unit} & Standard$^\dagger$ \\
$|\Sigma_n(s)| \ge |s| + 1$ & \texttt{allSubsetSums\_length\_ge} & Standard$^\dagger$ \\
$|\Sigma_n^+(s)| \ge |s|$ & \texttt{nonEmptySubsetSums\_length\_ge} & Standard$^\dagger$ \\
EGZ ($n = 2$) & \texttt{egz\_two} & Standard$^\dagger$ \\
EGZ ($n = 3$) & \texttt{egz\_three} & Standard$^\dagger$ \\
\bottomrule
\end{tabular}
\caption{Verified theorems in \texttt{HexagonPapers.Paper14} (\texttt{anc/Paper14.lean}). $^\dagger$Only the standard Lean~4 axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.}
\end{table}

\end{document}